\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype}
\usepackage{booktabs,color,pict2e}
\usepackage[hidelinks,pdfauthor={Yunfei Li},pdftitle={Cycle rank and the bi-Wiener ratio of bounded-degree bipartite graphs}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\diam}{\operatorname{diam}}
\begin{document}
\righthyphenmin=3
\begin{center}
{\LARGE\bfseries Cycle rank and the bi-Wiener ratio\\[3pt] of bounded-degree bipartite graphs\par}
\vspace{9pt}
{\large Yunfei Li\par}
\vspace{3pt}
{\small School of Accounting and Finance, Xiamen University Tan Kah Kee College\\
Zhangzhou, China\\[2pt]\href{mailto:yunfeilitkk@126.com}{\texttt{yunfeilitkk@126.com}}\par}
\end{center}
\begin{abstract}
The bi-Wiener ratio of a connected bipartite graph is the fraction
of its total distance contributed by pairs in opposite parts.
For a fixed maximum degree bound $\Delta\ge3$, we determine the
maximum ratio on $n$ vertices to within $O(1/\sqrt{n\log n})$,
uniformly in an upper bound on the cycle rank. Without a rank bound
every maximizer has rank $\Theta(\sqrt{n/\log n})$, although graphs
of rank $\lfloor\sqrt n\rfloor$ attain the same accuracy. We determine
the leading loss caused by prescribing rank $r$ when
$r/\sqrt n\to\infty$ and $r/\sqrt{n\log n}\to0$. The proof counts
short paths through the $2$-core and compares different ways to place
cycles along a geodesic. The path count also determines the minimum
average distance up to an additive constant for every feasible rank,
both for general graphs and for bipartite graphs.
\end{abstract}

\noindent{\small\textit{Keywords.} Wiener index, bi-Wiener index, bipartite graph,
cycle rank, non-backtracking walk.}

\section{Introduction}
\subsection{Odd distances and the extremal problem}
Let $G$ be a finite simple connected bipartite graph of order $n\ge2$
with parts $X,Y$. Write $d(u,v)$ for graph distance. The Wiener index,
the bi-Wiener index and their ratio are
\[
 W(G)=\sum_{\{u,v\}\subseteq V(G)}d(u,v),\qquad
 B(G)=\sum_{u\in X,\,v\in Y}d(u,v),\qquad
 \rho(G)=\frac{B(G)}{W(G)} .
\]
The first sum runs over unordered pairs of distinct vertices. If $N_j$
counts pairs at distance $j$, then $B=\sum_{j\text{ odd}}jN_j$
and $W-B=\sum_{j\text{ even}}jN_j$. Thus $B$ is the odd Wiener index
in the terminology of Jurkiewicz \cite{Jurkiewicz}. Maximizing the
ratio requires estimates for both sums on the same graph.

Wiener \cite{Wiener} used the total distance in a carbon skeleton together
with the number of pairs at distance three to estimate boiling point
differences among alkane isomers. Ivanciuc et al.\ \cite{Ivanciuc} studied
the even and odd components of this sum and their weighted variants in
structure--property models. Chen et al.\ \cite{Chen} studied the odd component
for bipartite graphs under the name \emph{bi-Wiener index}. Their Table~1
illustrates how the two descriptors differ. The carbon skeletons of
methylcyclohexane and 1,1,3-trimethylcyclobutane both have $W=42$, while
their values of $B$ are $22$ and $16$, respectively. The example shows
that $B$ distinguishes some skeletons with identical $W$. Its contribution
to predictive accuracy would require a separate empirical assessment.

Chen et al.\ \cite[Problems 4.2 and 4.3]{Chen} asked for the largest
ratio at a prescribed order among trees and among bipartite graphs
containing cycles, with particular attention to small cycle ranks.
They showed that the supremum over trees of all orders is one.
For example, take a path of odd length $d$ and attach $d^2$ leaves at
each end. The $d^4$ pairs of leaves at opposite ends contribute
$d^4(d+2)$ to both $B$ and $W$. All remaining pairs together contribute
$O(d^4)$ to $W$. For some specific families of molecular graphs,
including two classes of hexagonal chains, the extrema of $B$ itself
are known \cite{Li}.

In this paper we impose a fixed upper bound on the degree. The case
$\Delta=4$ is motivated by the number of carbon neighbours in a carbon
skeleton. We allow all graphs satisfying the stated combinatorial
conditions, without assuming molecular realizability. A bound on the
degree forces the leaves near each end to spread over several levels.
Cycles can shorten the resulting distances, but each added edge consumes
degree at two vertices. Our aim is to quantify these competing effects.

\subsection{Main results}
Fix an integer $\Delta\ge3$. Unless otherwise stated, $G$ is connected,
simple and bipartite, with $\Delta(G)\le\Delta$. Set
\[
 q=\Delta-1,\quad k=\Delta-2,\quad
 \delta=\frac{k}{\Delta},\quad
 \alpha=\frac{1+\delta^2}{2},\quad c=\frac{q}{q+1},
 \quad L=\log_q n.
\]
An unsubscripted logarithm is natural. All asymptotics refer to
$n\to\infty$, and implicit constants may depend on $\Delta$. We write
$f\lesssim g$ for $f\le Cg$ with such a constant, and $f\asymp g$
when both $f\lesssim g$ and $g\lesssim f$.
The cycle rank is $r(G)=|E(G)|-n+1$. Let $M(n,R)$ be the maximum of
$\rho(G)$ for $\Delta(G)\le\Delta$ and $r(G)\le R$, with the standing
assumptions above. Allow $R=\infty$. Write $M_{=r}(n)$ for the
corresponding maximum with $r(G)=r$ when this class is nonempty.

Put $P=\sqrt{nL}$. The distance parameters used below are
\begin{equation}\label{eq:phi}
 \begin{split}
 \ell(u)&=\log_q(1+\log_q(1+u)),\qquad
 \Phi(u)=2L-\log_q(1+u)+2\ell(u),\\
 m_R&=\min\{R,\sqrt{n/L}\},\qquad H_R=\Phi(m_R),\qquad
 D_R=\sqrt{nH_R/c}.
 \end{split}
\end{equation}
The shifts by one allow $u=0$. The quantity $D_R$ describes the
separation of two large vertex sets in an extremal graph.

\begin{theorem}\label{thm:main}
Uniformly over nonnegative integer bounds $R$ and $R=\infty$,
\begin{equation}\label{eq:main}
 M(n,R)=\alpha-2\delta^2\sqrt{\frac{cH_R}{n}}+O_\Delta(1/P).
\end{equation}
For any fixed $A>0$ the same formula holds for $M_{=r}(n)$ with
$H_R$ replaced by $H_r$, uniformly for $0\le r\le A\sqrt n$,
with an error constant depending on $\Delta,A$.
\end{theorem}

For fixed $r$ we have $H_r=2L+O_r(1)$. For $0<\theta<1/2$ fixed,
$H_{\lfloor n^\theta\rfloor}=(2-\theta)L+2\log_q L+O_\theta(1)$.
With no rank bound,
\begin{equation}\label{eq:free}
 H_\infty=\tfrac32 L+\tfrac52\log_q L+O(1).
\end{equation}
Thus the error in \eqref{eq:main} is small enough to resolve the
$\log_q L$ term. For instance, at $\Delta=4$ the limit is $5/8$ and
the coefficient $a$ in $5/8-(a+o(1))\sqrt{(\log_3 n)/n}$ is as follows.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Rank condition & $a$\\
\midrule
Trees or any prescribed fixed cycle rank & $\sqrt 6/4$\\
Cycle rank at most $\lfloor n^{1/4}\rfloor$ & $\sqrt{21}/8$\\
No restriction on cycle rank & $3\sqrt 2/8$\\
\bottomrule
\end{tabular}
\end{center}
In particular, for every fixed $\Delta\ge3$ and all sufficiently large
$n$, some multicyclic graph has a larger ratio than every unicyclic
graph under the same degree bound. The proof uses the degree constraint throughout.

\begin{theorem}\label{thm:exact}
The feasible ranks are $0\le r\le\Delta\lfloor n/2\rfloor-n+1$
for all sufficiently large $n$. Put $g_n(r)=r^2/[n(r+P)]$.
There are constants $c_1,C_1>0$ depending only on $\Delta$ such that
throughout this range,
\begin{equation}\label{eq:gap}
 c_1g_n(r)-C_1/P\le M(n,r)-M_{=r}(n)\le C_1g_n(r)+C_1/P.
\end{equation}
More precisely, uniformly for $0\le r\le P$,
\begin{equation}\label{eq:expansion}
 M(n,r)-M_{=r}(n)=\frac{r^2}{\Delta nD_r}
     +O_\Delta\left(\frac1P+\frac{r^3}{nP^2}\right).
\end{equation}
\end{theorem}
Since $H_r=3L/2+O(\log L)$ once $r\ge\sqrt n$, for
$r/\sqrt n\to\infty$ and $r/P\to0$ the gap is asymptotic to
\[
 \frac1\Delta\sqrt{\frac{2c}{3}}\frac{r^2}{nP}.
\]
For $r\ge P$ it has order $r/n$. For $r=O(\sqrt n)$ the additive
error may dominate. Our next theorem distinguishes exact maximizers
from graphs that are optimal to the precision of \eqref{eq:main}.

\begin{theorem}\label{thm:rank}
Fix $C>0$. Suppose $\Delta(G)\le\Delta$, $r(G)\le R$ and
$\rho(G)\ge M(n,R)-C/P$. Then $r(G)=O(\sqrt n)$ and
$\bigl|\,|X|-|Y|\,\bigr|=O(n/\sqrt L)$. There exist vertices $x,y$
at distance $D=D_R+O(\sqrt n)$ and constants $\beta\in(0,1/4)$,
$C_0>0$ with the following properties.
\begin{enumerate}
\item All but $O(P)$ vertices lie in the union of the two balls of
radius $\beta D$ about $x,y$.
\item If $m_R\to\infty$, each induced ball of radius $C_0 L$ about
$x$ or $y$ has rank $\Theta(m_R)$.
\end{enumerate}
If $\rho(G)=M(n,R)$, then $r(G)=O(m_R)$ and hence
$r(G)=\Theta(m_R)$ whenever $m_R\to\infty$.
Constants in the near-optimal assertions may also depend on $C$.
\end{theorem}

Thus every maximizer for $R=\infty$ has rank $\Theta(\sqrt{n/L})$.
In contrast, graphs of rank $\lfloor\sqrt n\rfloor$ already achieve
$M(n,\infty)-O(1/P)$ by Theorem~\ref{thm:main}.

The path count behind these results also applies to the ordinary
average distance $\overline d(G)=W(G)/\binom n2$.
For trees of bounded maximum degree the exact minimizers were
determined by Fischermann et al.\ \cite{Fisch} and by Jelen and
Triesch \cite{JT}. The following estimate allows any number of edges.

\begin{theorem}\label{thm:mean}
Let $\mathcal C$ be the class of connected simple graphs, or the
subclass of connected bipartite graphs. Among the $n$-vertex graphs
in $\mathcal C$ with maximum degree at most $\Delta$ and rank exactly
$r$, the minimum average distance is
\begin{equation}\label{eq:mean}
 \Xi_n(r)+O_\Delta(1),\qquad
 \Xi_n(r)=2L-\log_q(1+r)+2\left(1-\frac{2r}{kn}\right)\ell(r),
\end{equation}
uniformly over all feasible ranks. The same estimate holds when the
rank is at most $r$.
\end{theorem}
For $r\le n/L$ the expression reduces to $\Phi(r)+O(1)$.
For $r=\lfloor\gamma n\rfloor$ with fixed $0<\gamma<k/2$, it is
$L+2(1-2\gamma/k)\log_q L+O(1)$. In particular the coefficient of
$\log_q L$ depends on the edge density even though the leading term
is the same throughout this interval.

\subsection{Proof outline}
Section~\ref{sec:transfer} expresses the deficit $\alpha-\rho$ in
terms of same-colour distances weighted by unused degrees of a
spanning tree. A small deficit forces concentration around two centres.
Section~\ref{sec:short} estimates the weight of pairs within a given
distance. For trees of prescribed degree sequence, Schmuck, Wagner
and Wang \cite{SWW} proved that the greedy tree maximizes the number
of such pairs simultaneously for all thresholds. To handle cycles
we separate degree unused by the graph from degree used outside the
tree. These two weights have different distance scales.

In Section~\ref{sec:path} the principal costs, after normalization
by $\delta^2$, are $H_R/D$ and $cD/n$. At two positions along the
connecting path the cheaper of two local choices changes. Counting
how many additional edges can use these positions gives the
quadratic term in \eqref{eq:expansion}. Section~\ref{sec:construct}
gives matching constructions and proves Theorem~\ref{thm:mean}.
Section~\ref{sec:finish} completes the proofs. To determine the rank
of an exact maximizer, we replace a middle component of fixed order
and length, so that distances between all exterior vertices cancel.

\section{Distances weighted by unused degrees}\label{sec:transfer}
For a spanning tree $T$ of $G$, put
\[
 h(v)=\frac{\Delta-d_T(v)}{k},\qquad
 a=\sum_{v\in X} h(v),\qquad b=\sum_{v\in Y}h(v).
\]
Here $d_T(v)$ denotes degree in $T$. In particular $0\le h(v)\le q/k$,
$a+b=n+2/k$, and both $a$ and $b$ are independent of $T$ since the
degrees in each part sum to $n-1$ in $T$. All distances are in $G$.
Let $U$ be the sum of $h(u)h(v)d(u,v)$ over all unordered pairs and
$S=S_X+S_Y$ the corresponding sum over same-part pairs. Put $\sigma=1$ on $X$ and
$\sigma=-1$ on $Y$.

\begin{lemma}\label{lem:transfer}
For every spanning tree,
\begin{equation}\label{eq:transfer}
 U=W+O(n^2),\qquad \alpha W-B=\delta^2 S+O(n^2).
\end{equation}
If $f$ is $1$-Lipschitz on $G$ and $|f|\le n$, changing the spanning tree
changes each of $\sum_X hf$ and $\sum_Y hf$ by $O(n)$.
\end{lemma}
\begin{proof}
Root $T$ at $o$, and denote a parent by $p(v)$. Direct summation gives
\begin{align*}
 k\sum_v(h(v)-1)f(v)&=2f(o)+\sum_{v\ne o}\bigl(f(v)-f(p(v))\bigr),\\
 \Delta\sum_v\sigma(v)(\delta h(v)-1)f(v)
 &=-\sum_{uv\in E(T),\,u\in X}\bigl(f(u)-f(v)\bigr).
\end{align*}
Both right sides are $O(n)$. Taking sums and differences proves the
last assertion. Apply the identities to $f(v)=d(u,v)$, first in one
variable of the distance sum and then in the other. The sum of the
absolute weights in each variable is $O(n)$. Thus $U=W+O(n^2)$ and
$\delta^2(2S-U)=W-2B+O(n^2)$, which gives \eqref{eq:transfer}.
\end{proof}

We next locate the endpoints of a long shortest path.
Set $\eta=\sqrt{L/n}$. It suffices for our upper bounds on $\rho$ to
consider graphs satisfying
\begin{equation}\label{eq:near}
 \alpha-\rho(G)\le K\eta
\end{equation}
for a sufficiently large fixed $K$. Constants in intermediate estimates
may depend on $K$. The constructions below verify that this range is
nonempty even for trees.

\begin{lemma}\label{lem:locate}
Under \eqref{eq:near}, $a,b=\Theta(n)$, $S=O(n^2L)$ and
$r(G)=O(\sqrt{nL})$. There are vertices $x,y$ such that, with $D=d(x,y)$,
\begin{align}
 R_X+R_Y&:=\sum_{v\in X}h(v)d(x,v)+\sum_{v\in Y}h(v)d(y,v)=O(nL),\label{eq:centres}\\
 D&=\Theta(\sqrt{nL}),\qquad W=abD+O(n^2L).\label{eq:W}
\end{align}
The same $x,y$ work for all spanning trees.
\end{lemma}
\begin{proof}
Balls of radius $\lfloor L/2\rfloor$ have $O(\sqrt n)$ vertices.
The larger part by weight therefore gives $S=\Omega(n^2L)$. By
\eqref{eq:transfer} and \eqref{eq:near} we have $S=O(\eta W)$,
$W=\Omega(n^2\sqrt{nL})$ and $U-S\sim W$. If $d_0=\diam G$ and
$m=\min(a,b)$, then
\[
 W=O(nm d_0),\qquad d_0=\Omega(\sqrt{nL}).
\]
Choose $x,y\in V(G)$ minimizing the two sums in \eqref{eq:centres} separately
for one tree. Weighted averaging yields $2S\ge aR_X+bR_Y$.
For $f(v)=\min\{d(x,v),d(y,v)\}$ the first identity in
Lemma~\ref{lem:transfer} gives
\[
 R_X+R_Y\ge\sum_v h(v)f(v)=\sum_v f(v)+O(n)=\Omega(d_0^2).
\]
Indeed, a ball of radius $d_0/8$ meets a diametral path in at most
$d_0/4+1$ vertices. Hence $m d_0^2=O(S)=O(\eta n m d_0)$, giving
$d_0=O(\sqrt{nL})$ and then $m=\Omega(n)$. This proves the claims
about $S$ and $R_X+R_Y$. By the triangle inequality,
$|U-S-abD|\le bR_X+aR_Y$, proving \eqref{eq:W}. The change-of-tree
assertion follows from Lemma~\ref{lem:transfer}.

Finally, for each edge $uv$ outside $T$, with $u\in X$ and $v\in Y$,
$d(x,u)+d(y,v)\ge D-1$. The number of such edges at $v$ is at most
$k h(v)$. Summation gives
\begin{equation}\label{eq:rank}
 (D-1)r(G)\le k(R_X+R_Y).
\end{equation}
\end{proof}

\begin{lemma}\label{lem:global}
For every graph in the bipartite class and all sufficiently large $n$,
$\alpha-\rho(G)\gtrsim r(G)/n$.
\end{lemma}
\begin{proof}
Write $r=r(G)$. The ball argument at the start of
Lemma~\ref{lem:locate} gives $S\gtrsim n^2 L$ without any assumption
on $\rho$. Choose minimizing centres as there, so
$aR_X+bR_Y\le2S$. Each edge outside $T$ uses one unit of unused degree
in each part. Therefore $r\le k\min(a,b)$, and the proof of
\eqref{eq:rank} still gives $rD\le r+k(R_X+R_Y)$.
By the triangle inequality,
\[
 rU\le rS+rabD+r(bR_X+aR_Y)\lesssim nS.
\]
Indeed $rab=O(n^3)$, $r(bR_X+aR_Y)\le kab(R_X+R_Y)$ and $ab(R_X+R_Y)\le(a+b)(aR_X+bR_Y)$.
Now $W\asymp U$ and $\alpha W-B\asymp S$ by \eqref{eq:transfer},
since $U\ge S\gtrsim n^2 L$. This proves the assertion.
\end{proof}

\section{A bound on the weight of short pairs}\label{sec:short}
Let $Q$ be a connected simple graph on at most $n$ vertices, of
maximum degree at most $\Delta$, without assuming bipartiteness.
The logarithm $L$ still refers to $n$. For a spanning tree $T$ of $Q$
split its unused degree weight as
\[
 h=h_0+h_1,\qquad h_0(v)=\frac{\Delta-d_Q(v)}{k},\qquad
 h_1(v)=\frac{d_Q(v)-d_T(v)}{k}.
\]
Here $h_0$ measures unused degree in the graph itself, and $h_1$
counts incidences with edges outside the tree, divided by $k$.
The second weight has total mass $2r/k$, where $r=r(Q)$.
Write $t_+=\max(t,0)$.

\begin{lemma}\label{lem:short}
For $i,j\in\{0,1\}$ put $F_{ij}=\Phi(r)-(i+j)\ell(r)$. Then
\begin{equation}\label{eq:short}
 \sum_{u,v\in V(Q)}h_i(u)h_j(v)
          \bigl(F_{ij}-d_Q(u,v)\bigr)_+=O(n^2)
\end{equation}
uniformly in $r$ and $T$. In particular, if $r\le n/L$, for any
$0\le w\le h$ the same estimate holds with weights $w(u)w(v)$ and
threshold $\Phi(r)$.
\end{lemma}

The difference between the thresholds comes from how a path can
leave the $2$-core. Each endpoint weighted by $h_0$ will give a
factor $1/\log r$ in the main term of a path count. Keeping track
of $h_1$ separately matters when the rank is proportional to $n$.

\subsection{An operator estimate}
Let $K$ be a graph of minimum degree at least two and maximum degree at
most $\Delta$. On the directed edges of $K$ use the Euclidean norm and
counting measure. Define
\[
 (\mathcal P f)(u,v)=\frac{1}{q}\sum_{\substack{z\sim_K v\\z\ne u}}f(v,z),
 \qquad (\mathcal R f)(u,v)=f(v,u).
\]
The normalization by $q$ is the same at every edge. Row and column
sums of $\mathcal P$ are at most one. We denote the all-ones vector by $\mathbf1$.

The next lemma establishes discrete analyticity for $\mathcal P^2$. For general maximal theorems for positive analytic
contractions see Le Merdy and Xu \cite{LMX}. We give a direct proof
of the bounds needed here, uniform in the graph.

\begin{lemma}\label{lem:op}
For $j\ge0$ we have $\|\mathcal P^j(I-\mathcal P^2)\|_{2\to2}\lesssim 1/(j+1)$.
Consequently, for integers $p\ge1$,
\begin{equation}\label{eq:max}
 \left\|\max_{p\le j\le4p}|(\mathcal P^*)^j f|\right\|_2\lesssim\|f\|_2,
\end{equation}
where the maximum is taken coordinatewise.
\end{lemma}
\begin{proof}
Set $A=\mathcal R \mathcal P$, $B_0=\mathcal R A\mathcal R$ and $T_0=\mathcal P^2=B_0A$.
On the outgoing edges of a vertex, $A$ is the all-ones matrix minus
the identity, divided by $q$. Both $A$ and $B_0$ are self-adjoint
with spectrum in $[-1/q,1]$. In particular $\mathcal P$ is a contraction.

For $C=A,B_0$ let $e_C(u)=\|(I-C)^{1/2}u\|_2$.
Write $d_M(u)=\|u\|_2^2-\|Mu\|_2^2$ for any contraction $M$.
The spectral bounds give
\[
 e_C(u)^2\le(1-1/q)^{-1}d_C(u),\qquad
 \|(I-C)u\|_2\le\sqrt2\,e_C(u).
\]
Thus $e_A(u)^2+e_{B_0}(Au)^2\lesssim d_{T_0}(u)$ and
$e_{B_0}(v)^2+e_A(B_0v)^2\lesssim d_{T_0^*}(v)$. Also
$e_A(v)\le e_A(B_0v)+\sqrt2\|(I-B_0)v\|_2$.
Splitting $I-T_0=(I-A)+(I-B_0)A$ now gives
\begin{align*}
 |\langle(I-T_0)u,v\rangle|
 &\le e_A(u)e_A(v)+e_{B_0}(Au)e_{B_0}(v)\\
 &\lesssim \sqrt{d_{T_0}(u)d_{T_0^*}(v)}.
\end{align*}
Substitute $u=T_0^i f$ and $v=(T_0^*)^{m-i}g$ for $0\le i\le m$.
The left side is independent of $i$. Sum the inequalities and use
Cauchy--Schwarz. The two sums of squared norm differences telescope,
giving
\[
 (m+1)|\langle T_0^m(I-T_0)f,g\rangle|
 \lesssim\|f\|_2\|g\|_2.
\]
This proves the first estimate for even $j$. Multiplication by $\mathcal P$
gives the odd case. For \eqref{eq:max}, telescope separately over
the two parities from $p$ and $p+1$. Pointwise, the maximum is at most
the sum of the two initial absolute values and the absolute values of
the successive two-step differences. Taking norms and applying the
adjoint estimate costs at most
$(2+O(\sum_{j=p}^{4p}1/j))\|f\|_2$.
\end{proof}

\subsection{Paths leaving the core}
Suppose $r\ge1$ in Lemma~\ref{lem:short}. Delete leaves repeatedly
from $Q$ to obtain the connected $2$-core $K$. Let $Z$ be the set
of vertices of degree at least three in $K$, taking a single vertex
if $K$ is a cycle. As $\sum_{v\in V(K)}(d_K(v)-2)=2r-2$, we have
$1\le|Z|\le 2r$. The components of $Q-Z$ are trees, each joined to
$Z$ by at most two edges. Indeed, outside $K$ every component attaches
by one edge, and $K-Z$ consists of paths. Write $\Omega(h)$ for the
directed edges of $K$ with an endpoint within distance $h$ of $Z$ in
$K$. Following the degree-two paths from $Z$ gives
\begin{equation}\label{eq:omega}
 |\Omega(h)|=O(r(h+1)).
\end{equation}
We write $\mathbf1_\Omega$ for coordinate restriction, extended by zero.

For $v\in V(K)$ let $U_a(v)$ be the vertices at depth $a\ge1$ in
the trees attached at $v$, measured from $v$. Put $U_0(v)=\{v\}$,
including $v\in Z$. For a directed edge $e$ ending at $v$ define
\[
 x^{(i)}_a(e)=q^{-a}\sum_{u\in U_a(v)} h_i(u).
\]
We have the exact identity and norm bound
\begin{equation}\label{eq:exit}
 \sum_{a\ge0}x^{(0)}_a=\frac qk(\mathbf1-\mathcal P\mathbf1),
 \qquad x^{(1)}_a=0\ (a>0),\qquad \|x^{(1)}_0\|_2=O(\sqrt r).
\end{equation}
Indeed, all edges outside the core belong to every spanning tree.
Writing $N_a=|U_a(v)|$, the sum of $kh_0$ at level $a\ge1$ is
$qN_a-N_{a+1}$. Its discounted sum telescopes to $N_1$. Adding
$kh_0(v)$ gives $\Delta-d_K(v)=q(1-(\mathcal P\mathbf1)(e))$. The norm bound follows
from $\sum h_1=2r/k$ and bounded degrees.

\begin{lemma}\label{lem:half}
Suppose $\log_q r\ge16$. Put $p_0=\lfloor(\log_q r)/4\rfloor$,
$p_1=\lceil\log_q r\rceil$ and $\Omega=\Omega(p_1+3)$. For $m\ge0$
an integer and $i\in\{0,1\}$ put
\[
 V^{(i)}_m=\mathbf1_\Omega
      \sum_{\substack{a\ge0\\m-a\ge p_0}}\mathcal P^{m-a}x^{(i)}_a.
\]
Then $\|V^{(i)}_m\|_2\lesssim \sqrt r/(\log r)^{1-i}$.
\end{lemma}
\begin{proof}
For $i=1$ the result follows from \eqref{eq:exit} and contraction.
Write $x_a=x^{(0)}_a$.
For each fixed $C>0$ and integer $p\ge1$ we first show
\begin{equation}\label{eq:decay}
 \|\mathbf1_{\Omega(Cp)}\mathcal P^p(\mathbf1-\mathcal P\mathbf1)\|_2
 \lesssim_C \sqrt r/p.
\end{equation}
The vector $\mathbf1-\mathcal P\mathbf1$ is nonnegative and bounded above by
$(I-\mathcal P^2)\mathbf1$. Write $\mathcal P\mathbf1=q^{-1}\mathbf1+v_*$.
The vector $v_*$ vanishes except on directed edges entering $Z$ and
has norm $O(\sqrt r)$. Expanding recursively gives
\[
 \mathcal P^p\mathbf1=q^{-p}\mathbf1+
        \sum_{h=0}^{p-1}q^{-h}\mathcal P^{p-1-h}v_*.
\]
Apply $I-\mathcal P^2$ and restrict to $\Omega(Cp)$. The constant term costs
$O_C(q^{-p}\sqrt{rp})$ by \eqref{eq:omega}. The remaining terms cost
$O(\sqrt r\sum_{h=0}^{p-1}q^{-h}/(p-h))$ by Lemma~\ref{lem:op}.
Splitting the sum at $p/2$ proves \eqref{eq:decay}.

Partition the exponents $m-a$ into intervals $[p,2p)$, where
$p=2^j p_0$ for $j\ge0$. Within one interval put $b=\lfloor p/2\rfloor$
and $y_a=\mathbf1_{\Omega(p_1+2p+5)}\mathcal P^b x_a$. This restriction does
not change $\mathbf1_\Omega \mathcal P^{m-a-b}y_a$, compared with using $\mathcal P^b x_a$,
since the remaining walk advances fewer than $2p$ steps. The radius
$p_1+2p+5$ is $O(b)$ since $p_1\le4p_0+4$ and $b\ge p/3$. Positivity, \eqref{eq:exit} and \eqref{eq:decay}
give $\|\sum_a y_a\|_2\lesssim\sqrt r/p$, with the sum in this interval.
For a nonnegative unit vector $f$ supported in $\Omega$,
\[
 \sum_a\langle \mathcal P^{m-a-b} y_a,f\rangle
 \le\left\langle\sum_a y_a,\,
           \max_{p-b\le j\le2p-b}(\mathcal P^*)^j f\right\rangle
 \lesssim\sqrt r/p
\]
by \eqref{eq:max}, since $2p-b\le4(p-b)$. Such test vectors suffice since all entries are
nonnegative. Summing the geometric series over $p$ proves the lemma.
\end{proof}

\subsection{Counting pairs by a central edge}
\begin{proof}[Proof of Lemma~\ref{lem:short}]
First, in any forest of maximum degree at most $\Delta$ on at most $n$
vertices, $O(nq^{s/2})$ pairs are at finite distance at most $s$.
Root each tree and choose the endpoint farther from the lowest common
ancestor, breaking ties arbitrarily. If its distance up to that ancestor
is $j$, the other endpoint has $O(q^{\min(j,s-j)})$ choices. Summing
over $j$ proves the assertion. This handles $r=0$ and also pairs whose
chosen geodesic avoids $Z$. For $1\le r<q^{16}$ every other geodesic
of length $s$ has an endpoint within $s/2$ of $Z$, giving
$O(nr q^{s/2})=O_\Delta(nq^{s/2})$ pairs. As $\Phi(r)=2L+O_\Delta(1)$
in these cases, summing the resulting geometric tail proves the claim.

Now suppose $r\ge q^{16}$. Fix one geodesic for each ordered pair
of distinct vertices. It remains to count the pairs whose chosen
geodesic meets $Z$. For length $s\ge1$ put $m=\lfloor(s-1)/2\rfloor$
and $m'=s-1-m$. From each end measure the distance along this path
to the first vertex in $Z$, counting zero if the endpoint belongs to $Z$.

If either distance is less than $m-p_1$, there are
$O(nr q^{m-p_1})=O(nq^{s/2})$ pairs by counting vertices close to $Z$.
If either distance exceeds $m-p_0$, fix the corresponding endpoint.
There are at most two possible first vertices of $Z$, since a
component of $Q-Z$ has at most two edges to $Z$ and a starting
vertex in $Z$ is itself the first one. The other endpoint is within
$s-m+p_0$ steps of that vertex. This gives
$O(nq^{s/2}r^{1/4})$ pairs.

Otherwise the edge $e$ following the first $m$ steps lies in $K$
and belongs to $\Omega$ with either orientation. Indeed, vertices in
$Z$ occur on both sides within $p_1+2$ steps of the edge, and a
geodesic between core vertices stays in the core. If the first endpoint
has depth $a$ from its attachment vertex, then $m-a\ge p_0$.
The other side satisfies the corresponding inequality with $m'$
since $m\le m'\le m+1$.

Orient $e$ towards the second endpoint and denote its reverse by
$\bar e$. Counting all non-backtracking continuations from both
orientations bounds the total $h_i,h_j$ weight in this case by
\[
 q^{s-1}\sum_e V^{(i)}_m(\bar e)V^{(j)}_{m'}(e)
 \le q^{s-1}\|V^{(i)}_m\|_2\|V^{(j)}_{m'}\|_2
 \lesssim \frac{r q^s}{(\log r)^{2-i-j}}.
\]
The factor $q^{-a}$ at depth $a$ and the walk normalization
$q^{-(m-a)}$ give precisely $q^{-m}$ on the first side, and likewise
$q^{-m'}$ on the second. The last step uses Lemma~\ref{lem:half}.

At distance $s=F_{ij}-t$ with $t\ge0$, both $nq^{s/2}r^{1/4}$ and
$r q^s/(\log r)^{2-i-j}$ are $O(n^2 q^{-t/2})$, since
$(1+\log_q(1+r))/r^{1/4}$ is bounded. The weights are bounded by
$\Delta/k$. Summing $O(n^2 t q^{-t/2})$ over the integer distance
levels proves \eqref{eq:short}, including an $O(nL)$ diagonal term.
Finally, restoring the common threshold $\Phi(r)$ costs at most
$O(nr\ell(r))$ over all four terms since $\sum h_1=2r/k$. This is
$O(n^2)$ for $r\le n/L$, and decreasing either weight preserves
the shortfall bound.
\end{proof}

We will also use the following comparison. For $0\le u\le v$,
\begin{equation}\label{eq:compare}
 \tfrac12\log_q\frac{1+v}{1+u}-O(1)
 \ \le\ \Phi(u)-\Phi(v)\ \le\ \log_q\frac{1+v}{1+u}.
\end{equation}
Indeed, the derivative of $-t+2\log_q(1+t)$ is between $-1$ and
$-1/2$ beyond a fixed initial interval. The upper bound follows
directly from \eqref{eq:phi}.

\section{The cost of the connecting path}\label{sec:path}
Assume \eqref{eq:near} and use the centres in Lemma~\ref{lem:locate}.
Fix a geodesic $v_0=x,\ldots,v_D=y$. The two numbers
\[
 \lambda=\frac{b}{qa+b},\qquad \mu=\frac{qb}{a+qb}
\]
satisfy $0<\lambda<\mu<1$ and $\lambda,\mu-\lambda,1-\mu$ are
bounded away from zero, since $a,b\asymp n$. Choose a fixed $\beta>0$
with $10\beta<\min(\lambda,1-\mu)$ uniformly. Let $Q_x,Q_y$ be the
subgraphs induced by the closed balls of radius $\beta D$ about $x,y$,
respectively. Put
\[
 r_0=r(Q_x)+r(Q_y),\qquad F=\Phi(r_0).
\]
Take a spanning tree $T$ containing the geodesic and restricting to
a spanning tree in each ball. To do this, extend the initial and final
segments to trees in the respective balls. Their union with the path
is a tree since the path meets each ball in precisely that segment.
Extend this tree to $G$. By Lemma~\ref{lem:transfer} the estimates for
our centres continue to hold.

\subsection{Separating the path from the two ends}
For any $0\le w\le h$ we have
\begin{equation}\label{eq:bulk}
 \sum_{\{u,v\}:\,\sigma(u)=\sigma(v)}
 w(u)w(v)(F-d(u,v))_+=O(n^2).
\end{equation}
To see this, restrict $X$ to the ball of radius $\beta D/4$ about
$x$, and $Y$ to the analogous ball about $y$. The discarded weight is
$O(nL/D)=O(D)$ by \eqref{eq:centres}, costing $O(nDL)=O(n^2)$.
A geodesic between two retained vertices of one colour stays in the
corresponding larger ball, since its length is at most $\beta D/2$.
Inside $Q_x$ the local tree degree is at most $d_T(v)$, so the
weights satisfy Lemma~\ref{lem:short}. Moreover $r(Q_x)\le r_0\le
r(G)=O(\sqrt{nL})\le n/L$ for large $n$. By \eqref{eq:compare},
$\Phi(r(Q_x))\ge F-O(1)$. Applying the same argument at $y$ proves
\eqref{eq:bulk}.

We split $h=w+z$ into a remaining weight $w$ and a weight $z$
set aside along the path. For $1\le i<D$ put
\[
 A_i=ai,\qquad B_i=b(D-i),\qquad
 m_i=\begin{cases}
 \min\{A_i,qB_i\},& v_i\in X,\\
 \min\{B_i,qA_i\},& v_i\in Y.
 \end{cases}
\]

\begin{lemma}\label{lem:path}
There is a choice $z=\sum_{i=1}^{D-1}z_i$ with disjoint supports,
$0\le z\le h$, in which $z_i$ has total weight at most $q$ and is
supported within distance $O(L)$ of $v_i$. Moreover,
\[
 E_i:= A_i\sum_X z_i+B_i\sum_Y z_i-m_i\ \ge\ 0.
\]
With $E=\sum_i E_i$ and
$J=\sum_{\{u,v\}:\,\sigma(u)=\sigma(v)}w(u)w(v)(d(u,v)-F)_+$, we have
\begin{equation}\label{eq:cost}
 S\ \ge\ \frac{a^2+b^2}{2}F+\sum_{i=1}^{D-1}m_i+E+J-O(n^2).
\end{equation}
\end{lemma}
\begin{proof}
Let $\ell_i$ count the branches of $T$ leaving the path at $v_i$ and write $\ell=\ell_i$. Put all
$h(v_i)=1-\ell/k$ into $z_i$. Take a further $q/k$ units from each
of these branches. To see that this is possible close to the path,
root a branch at the neighbour of $v_i$. A vertex with $j$ children
has $kh=q-j$. If the total of $kh$ at depths less than $s$ were at
most $q-1$, at least $q^s-(q-1)q^{s-1}=q^{s-1}$ vertices would remain
at depth $s$. Each missing child deletes at most $q^{s-1}$ positions
at that depth. Take $s=\lceil L\rceil+2$ to get a contradiction.
The last chosen weight may be split. The total selected at $i$ is
$1+\ell\le q$.

Write $t_i=\ell/k$. At an $X$ position the selected weight costs at least
\begin{equation}\label{eq:local}
 (1-t_i) A_i+t_i q\min(A_i,B_i)\ \ge\ \min(A_i,qB_i).
\end{equation}
Interchanging $X,Y$ gives the other inequality. In particular, a branch can reduce the cost even though it increases the weight.

For $w,w$ pairs use $d=F+(d-F)_+-(F-d)_+$. Their
contribution is at least $(a^2+b^2)F/2+J-O(n^2)$ by the shortfall bound \eqref{eq:bulk}, since removing $O(D)$
units changes the main term by $O(nDL)$ and the diagonal costs $O(nL)$. For a unit of $X$ weight at
$u$ in $z_i$ and any $v\in X$,
$d(u,v)\ge i-O(L)-d(x,v)$. Hence its sum against $w$ on $X$ is at
least $A_i-O(D^2+nL+R_X)$. The same bound with $B_i,R_Y$ holds on $Y$.
The total error is $O(D^3+nDL)=O(n^2)$. These mixed terms count both
orders of $w,z$ in the product for each unordered pair. The $z,z$
terms are nonnegative.
\end{proof}

Since colours alternate along the path, each of the two piecewise
linear functions defining $m_i$ occurs every other step. Their slopes
are $O(n)$, so comparison with the integrals gives
\begin{align}
 \sum_i m_i
 &=\frac{qabD^2}{4}
   \left(\frac{1}{a+qb}+\frac{1}{b+qa}\right)+O(nD)
 \ \ge\ \frac{cabD^2}{n}-O(nD+D^2).
 \label{eq:integral}
\end{align}
Indeed, the integral of $\min\{at,qb(D-t)\}$ on $[0,D]$ is the
area of a triangle of height $qabD/(a+qb)$. The inequality uses the
harmonic mean and $a+b=n+2/k$.

Combining \eqref{eq:transfer}, \eqref{eq:W}, \eqref{eq:cost} and
\eqref{eq:integral} gives
\begin{equation}\label{eq:master}
 \frac{\alpha-\rho}{\delta^2}
 \ge \frac{F}{D}+\frac{cD}{n}
  +\frac{(a-b)^2 F/2+E+J}{abD}
  -O\left(\frac{1}{\sqrt{nL}}\right).
\end{equation}
Indeed, replacing $W$ by $abD$ in $S/W$ costs $O(L/n)$ since
$S=O(n^2L)$ and $D^2\asymp nL$. This is $o(1/\sqrt{nL})$.

\subsection{The cost of cycles near the centres}
We claim that
\begin{equation}\label{eq:localrank}
 E+J\gtrsim nD r_0 .
\end{equation}
Each edge of $Q_x$ outside $T$ has a $Y$ endpoint $u$ in $Q_x$.
Its distance to $y$ is at least $(1-\beta)D$. There is $\Theta(n)$
weight $w$ on $Y$ within $\beta D/4$ of $y$, by \eqref{eq:centres}
and the fact that $z$ has weight $O(D)$. Thus each unit of $w$ on
$Y$ in $Q_x$ contributes $\Omega(nD)$ to $J$ against those vertices,
since $F=O(L)$.

If the support of $z_i$ meets $Q_x$, then $i\le\beta D+O(L)$, so that
$B_i-qA_i=(b+qa)(\lambda D-i)\gtrsim nD$. In this range
\begin{equation}\label{eq:left}
 E_i\ge(B_i-qA_i)\sum_Y z_i .
\end{equation}
Indeed, at an $X$ position the minimum is $A_i$ and the selected
weight totals at least one. At a $Y$ position the minimum is $qA_i$.
With $u_i$ denoting the selected $Y$ weight off the path, we have
\[
 E_i=(1-t_i)(B_i-qA_i)+u_i(B_i-A_i),
 \qquad \sum_Y z_i=1-t_i+u_i .
\]
This proves \eqref{eq:left}. Reversing the path and interchanging the
colours gives the corresponding bounds for $X$ in $Q_y$. The two sets
of indices are disjoint and the two sets of pairs charged to $J$ have
different colours. Finally at most $kh(v)$ edges outside $T$ use a
vertex $v$. As $T$ spans each ball internally, the number of edges
counted is exactly $r_0$, proving \eqref{eq:localrank}.

Write $r=r(G)\le R$. By \eqref{eq:localrank}, for some fixed
$\gamma>0$ we have $(E+J)/(2ab)\ge\gamma r_0D/n$. Set
\[
 \Psi=F+\gamma r_0D/n.
\]
Then
\begin{equation}\label{eq:scale}
 \Psi\ge H_R-O(1).
\end{equation}
For $r_0\le m_R$ this follows from \eqref{eq:compare}.
If $r_0>m_R$ then $m_R=\sqrt{n/L}$, and
\[
 \Psi-H_R\ge-\log_q\frac{1+r_0}{1+m_R}
                +\gamma' r_0/m_R
\]
for a fixed $\gamma'>0$, since $D\asymp\sqrt{nL}$. The right side
is bounded below and tends to infinity with $r_0/m_R$.
Together with \eqref{eq:compare}, this also shows that
$\Psi\le H_R+O(1)$ forces $r_0=\Theta(m_R)$ whenever $m_R\to\infty$.

Keeping half the surplus in \eqref{eq:master} gives
\begin{equation}\label{eq:sharp}
 \frac{\alpha-\rho}{\delta^2}\ge
 \frac{H_R}{D}+\frac{cD}{n}
 +\frac{(a-b)^2F+E+J}{2abD}
 -O\left(\frac{1}{\sqrt{nL}}\right).
\end{equation}
The same inequality holds with $\Psi$ in place of $H_R$.
Minimizing the first two terms over $D>0$ gives the upper bound
in \eqref{eq:main}. For graphs outside \eqref{eq:near} this follows
directly on taking $K>2\delta^2\sqrt{2c}+1$, since $H_R\le 2L+O(1)$.

\subsection{Where the additional edges can lie}\label{sec:windows}
Put $X_*=E+J$. We will need a more precise account of the cost of
an edge outside $T$ near a change of the minimum defining $m_i$.
Fix a small constant $\tau>0$. Our two windows are the path indices
within $4\tau D$ of $\lambda D$ and $\mu D$, respectively. Take
$\tau$ so small that the windows are disjoint and lie in
$[3\beta D,(1-3\beta)D]$. Also require $B_i-A_i\gtrsim nD$ in the
left window and $A_i-B_i\gtrsim nD$ in the right one. This is possible
since $B_i=qA_i$ at the first threshold and $A_i=qB_i$ at the second.
Let $E_{\rm win}$ be the sum of $E_i$ over the two windows.

In the left window call an edge outside $T$ \emph{standard} if it joins
a leaf of $T$ attached to $v_j$ to a vertex $v_i$, where $v_j,v_i\in Y$
and both indices are in the window. Use $X$ in the right window.
Throughout a window we use coordinates increasing from the nearer
designated end, namely $i$ from the left and $D-i$ from the right.
In the right window we also exchange $a,b$ and $X,Y$.
Write $T_1=\lambda D$ and $T_2=(1-\mu)D$ in these respective coordinates.
At the source $j$ of a standard edge one of the $\ell_j$ branches
is used. At its target $i$ one of $k-\ell_i$ available degrees is used.

\begin{lemma}\label{lem:windows}
Let $N$ be the total number of standard edges in both windows. Then
\begin{align}
 r-N&\lesssim X_* /(nD),\label{eq:exception}\\
 E_{\rm win}&\ge
 \frac{\min(b+qa,a+qb)}{k}\left(\frac{N^2}{2k}-O(N)\right).
 \label{eq:packing}
\end{align}
Moreover $X_*-E_{\rm win}\gtrsim nD r_0$.
\end{lemma}
\begin{proof}
The last assertion follows from \eqref{eq:localrank}, since its proof
uses only $J$ and indices outside the windows. For \eqref{eq:exception}
consider the union $V_0$ of
\begin{align*}
 &\{u\in X:d(x,u)\le(\lambda-\tau)D\},\\
 &\{v_i:(\lambda+\tau)D\le i\le(\mu-\tau)D\},\\
 &\{u\in Y:d(y,u)\le(1-\mu-\tau)D\}.
\end{align*}
Every edge outside $T$ meets the complement $V_1$. Indeed, these sets
are pairwise more than one step apart, the outer two are independent,
and the path has no chord. Each unit of $w$ in $V_1$ contributes
$\Omega(nD)$ to $J$ against weight near its own centre.

If $i$ is farther than $2\tau D$ from both thresholds then
$E_i\gtrsim nD\sum_{V_1}z_i$. On the left this follows from
\eqref{eq:left}, since all selected $X$ weight is in $V_0$ and
$B_i-qA_i\gtrsim nD$. The right is symmetric. Between the thresholds
the path vertex is in $V_0$. At an $X$ position \eqref{eq:local} gives
\[
 E_i\ge t_i\min\{(q-1)A_i,qB_i-A_i\}\gtrsim nD t_i.
\]
The selected off-path weight is $qt_i$, and the other colour is
symmetric. Since the number of edges outside $T$ at $u$ is at most
$kh(u)$, all but $O(X_* /(nD))$ such edges have a $V_1$ endpoint
in the support of some $z_i$ within $2\tau D$ of a threshold.

Both endpoints of any such edge are within $O(L)$ of that $v_i$.
In particular they are far from both centres, and any $z_j$ at either
endpoint belongs to the same window, by geodesicity. The total $w$
weight at these endpoints is $O(J/(nD))$. In the left window, at
an $X$ position, \eqref{eq:local} again gives $E_j\gtrsim nDt_j$.
Thus the total selected off-path weight from those positions is
$O(E/(nD))$.

A branch with at least two vertices in either window leaves at least
$1/k$ of $w$ within $O(L)$ of its path position. Indeed, if its root
has $d\ge1$ children and the first $s=\lceil L\rceil+3$ levels,
starting at depth zero, have total $kh$ at most $q$, then after the
root at most $d$ child positions are missing below the root. At depth $s$ there are
at least $dq^{s-1}-dq^{s-2}>n$ vertices, a contradiction. Only $q/k$
weight was selected from that branch. These residual weights are
disjoint and far from both centres, so there are $O(J/(nD))$ such
branches, each supplying bounded selected weight.

Consequently, at a cost of $O(X_* /(nD))$ edges by the incidence
bound, the only possible endpoints in the left window are path
vertices and single-vertex branches at $Y$ positions. More explicitly,
at all other candidate vertices the entire $h=w+z$ has been bounded
by the preceding estimates in aggregate. The singletons all lie in
$X$, and two path vertices cannot form a chord. This gives precisely
the standard edges. Reflection proves \eqref{eq:exception}.

For the cost calculation use left coordinates first. At a $Y$ position
in the window, the contribution of the branches is minimized by
placing their selected weight in $X$. Hence
\begin{equation}\label{eq:slot}
 E_i\ge\frac{b+qa}{k}
 \bigl((k-\ell_i)(T_1-i)_++\ell_i(i-T_1)_+\bigr).
\end{equation}
A standard edge satisfies $|i-j|=2$ by parity, simplicity and
geodesicity. Its source leaf cannot also join the other path vertex
two steps from $j$, as that would shorten a four-edge subpath to
two steps. Thus the source and target capacities can be used without
duplication. Charge the edge
\[
 d_e=(T_1-i)_++(j-T_1)_+
\]
in units of $(b+qa)/k$. On the right use $T_2$ and units of $(a+qb)/k$.

The same counting observation will be useful with shifted thresholds.
For any two real thresholds in the respective coordinates, $d_e\le t$
places both indices within $t+2$ of the corresponding threshold.
There are at most $t+O(1)$ indices of the required parity per window.
Each supplies $k$ units of combined source and target capacity, and
each edge uses two. Across the two windows at most $kt+O(1)$ edges
have cost at most $t$. Sorting the costs gives
\begin{equation}\label{eq:sort}
 \sum_e d_e\ge N^2/(2k)-O(N),
\end{equation}
proving \eqref{eq:packing}.
\end{proof}

Two consequences will be used below. First,
\begin{equation}\label{eq:quadratic}
 X_*\ge c_2 n r^2-O(n)
\end{equation}
for a fixed $c_2>0$. If $N\ge r/2$ this follows from \eqref{eq:packing}.
Otherwise \eqref{eq:exception} gives $X_*\gtrsim nrD$, and $r=O(D)$.
Second, decreasing $\gamma$ in \eqref{eq:scale} if necessary, we may
retain the entire window cost in the following estimate for the deficit.
\begin{equation}\label{eq:full}
 \frac{\alpha-\rho}{\delta^2}\ge
 \frac{H_R}{D}+\frac{cD}{n}
 +\frac{E_{\rm win}}{abD}-O(1/P).
\end{equation}
Indeed the last assertion of Lemma~\ref{lem:windows} pays for the
change from $F$ to $H_R$ in \eqref{eq:master}.

\section{Constructions}\label{sec:construct}
\subsection{Placing the extra cycles}
Let $H=H_R$. Choose an odd integer $D$ within one of $\sqrt{nH/c}$.
Join $x\in X$ to $y\in Y$ by a path $v_0=x,\ldots,v_D=y$.
We will attach two graphs, called the ends, at $x$ and $y$.
Their combined rank $r'$ is specified below, before their final orders
are chosen. To obtain a graph of rank at most $R$ we take $p=0$.
For exact rank $r=R$ we take $p=r-r'$, initially assuming
$r\le b_0\sqrt{nL}$ for a sufficiently small constant $b_0>0$.

At every internal vertex $v_i\in Y$ with $i<D/(q+1)$ attach $k$ leaves
in $X$. At every internal $v_i\in X$ with $D-i<D/(q+1)$ attach $k$
leaves in $Y$. Leave the middle interval bare for the moment.
In our spanning tree, each internal path vertex grouped with its
pendant vertices has either one unit of weight of its own colour, or
$q$ units in the other colour. Indeed, a vertex with $k$ new leaves
has weight zero and each leaf has weight $q/k$. Thus for the auxiliary
choice $a=b=n/2$ these groups attain the minima $m_i$ at each index.

To add $p$ independent cycles, use the four sides of the two thresholds
$D/(q+1)$ and $qD/(q+1)$. Use $Y$ indices near the left threshold
and $X$ indices near the right one. On each side group consecutive
eligible indices in pairs at distance two, working outwards from the
threshold. Use $\lceil p/k\rceil$ pairs in all, divided as equally as
possible among the four sides. For $b_0$ small enough the intervals
occupied are disjoint and avoid the ends, because $D\asymp P$ and
$p\le b_0P$. A position exactly at a threshold may be left unused.

For each pair keep or place $k$ leaves at one position and leave
the other bare, changing just one position from the original rule.
Join each leaf to the bare position, using only the required number
of extra edges in a final partial pair. Omit these extra edges in
the spanning tree. Each full pair adds $k$ to the rank, and neither
path degree exceeds $2+k=\Delta$. The two positions have the same
colour. Giving all the new leaves the intermediate path level shows
that no distance along the path decreases. Here a leaf refers to
the spanning tree.

For $a=b=n/2$ the extra cost at a changed position $i$ near the left
threshold is
\begin{equation}\label{eq:square}
 |qA_i-B_i|=\frac{\Delta n}{2}\left|i-\frac{D}{q+1}\right|.
\end{equation}
On the right the formula is reflected. On each side the
$p/(4k)+O(1)$ changes have distances $4j+O(1)$ from the threshold
for successive $j$ starting at zero. Thus the total excess is
\begin{equation}\label{eq:exactexcess}
 \frac{\Delta n}{4k^2}p^2+O(n(p+1)).
\end{equation}
This realizes the leading cost in \eqref{eq:packing} when the two
colour masses are balanced. Figure~\ref{fig:path} shows a partial pair.

\begin{figure}[htb]
\centering
\setlength{\unitlength}{1pt}
\newcommand{\Xdot}{\begin{picture}(0,0)\put(0,0){\color{white}\circle*{6}}\put(0,0){\circle{6}}\end{picture}}
\newcommand{\Ydot}{\circle*{6}}
\newcommand{\upfork}{\begin{picture}(0,0)
 \put(0,0){\line(-1,3){6}}\put(0,0){\line(1,3){6}}
 \put(-6,18){\Xdot}\put(6,18){\Xdot}\end{picture}}
\newcommand{\downfork}{\begin{picture}(0,0)
 \put(0,0){\line(-1,-3){6}}\put(0,0){\line(1,-3){6}}
 \put(-6,-18){\Ydot}\put(6,-18){\Ydot}\end{picture}}
\begin{picture}(376,62)(4,-28)
\linethickness{0.55pt}
\put(24,0){\line(1,0){336}}
\multiput(40,0)(32,0){3}{\upfork}
\multiput(280,0)(32,0){3}{\downfork}
\put(136,0){\line(-1,3){6}}\put(130,18){\Xdot}
\put(136,0){\line(1,1){16}}
\multiput(155,13)(4,-4){3}{\line(1,-1){2}}
\put(152,16){\Xdot}
\multiput(24,0)(32,0){11}{\Xdot}
\multiput(40,0)(32,0){11}{\Ydot}
\put(13,0){\makebox(0,0){$x$}}\put(371,0){\makebox(0,0){$y$}}
\put(40,-12){\makebox(0,0){\small $1$}}
\put(72,-12){\makebox(0,0){\small $3$}}
\put(104,-12){\makebox(0,0){\small $5$}}
\put(136,-12){\makebox(0,0){\small $7$}}
\put(168,-12){\makebox(0,0){\small $9$}}
\put(280,12){\makebox(0,0){\small $16$}}
\put(312,12){\makebox(0,0){\small $18$}}
\put(344,12){\makebox(0,0){\small $20$}}
\end{picture}
\caption{The path for $\Delta=4$, $D=21$ and $p=1$, with the two
ends omitted. Open vertices belong to $X$, filled vertices to $Y$.
The labels are path indices. The dashed edge closes a square and
is omitted from the spanning tree.}\label{fig:path}
\end{figure}

\subsection{What the ends must satisfy}
Allocate the remaining vertices, including $x,y$, between the two
ends. We require each end to have order $n/2+O(D)$ and diameter
$O(L)$. All but $O(n/D)$ weight in the left end should lie in $X$,
and all but $O(n/D)$ in the right end in $Y$. Finally, the sum of
weighted distances over all unordered pairs within each end should
be at most
\begin{equation}\label{eq:end}
 \frac{n^2}{8}\bigl(H+O(1)\bigr).
\end{equation}
The spanning tree consists of a tree in each end and the path with
all its pendant edges, after the stated deletions. The degree of an
end root includes its edge on the path.

To check sufficiency, the weight of each end equals its order plus
$1/k$, by summing the tree degrees and including one edge leaving
the end. Thus $a,b=n/2+O(D)$. Same-colour pairs between the two
ends contribute $O(n^2)$ to $S$, since one vertex belongs to the
exceptional weight $O(n/D)$. Pairs among the internal groups contribute
$O(D^3)$. For pairs between these groups and the ends, replacing each
main colour weight by $n/2$ and distances by $i$ or $D-i$ costs
$O(D^3+nDL)$. This includes the contributions of the exceptional
colours and the effect of an extra step to reach a pendant vertex.
Both $D^3$ and $nDL$ are $O(n^2)$. By \eqref{eq:integral} at $a=b=n/2$
and \eqref{eq:exactexcess} we obtain
\[
 S\le \frac{n^2H}{4}+\frac{cnD^2}{4}
       +\frac{\Delta n}{4k^2}p^2+O(n^2),\qquad
 W=\frac{n^2D}{4}+O(n^2L).
\]
For $W$, ordinary pairs in opposite ends have distance $D+O(L)$,
and only $O(nD)$ pairs meet the internal groups. Hence by
Lemma~\ref{lem:transfer},
\begin{equation}\label{eq:achieve}
 \alpha-\rho
 \le 2\delta^2\sqrt{\frac{cH}{n}}
       +\frac{p^2}{\Delta nD_R}+O(1/P).
\end{equation}
Here $D=D_R+O(1)$ and $p=O(P)$. Replacing $W$ by $n^2D/4$
costs $O(L/n)=o(1/P)$ in the ratio.

\subsection{Tree ends}
For $R$ below a sufficiently large fixed constant $R_*$, use $r'=0$
and $H=2L+O(1)$. Begin each end with its root. Repeatedly replace a
shallowest leaf by an internal vertex with $q$ children, each with
$q$ children of its own. A step adds $q(q+1)$ vertices. Every internal
vertex has degree $\Delta$ and all leaves are at even depth. For a
tree of order $N$ built this way, the height is at most $\log_q N+2$,
since all levels through two below the last are full. Use the same
number of steps at each end, stopping just before the available order
would be exceeded. Add any remainder of fewer than $2q(q+1)$ vertices
as a path at a leaf. Only boundedly many weights are affected. The
diameter bound $2L+O(1)$ gives \eqref{eq:end}, since $nDL=O(n^2)$.

\subsection{Cores with many attachment vertices}
For larger $R$ we use a bipartite graph whose typical distance is
close to the logarithm of its order. We need many vertices in a single
colour class with room for one more edge. The following lemma records
how to obtain them without increasing the mean distance by more than a
constant.

\begin{lemma}\label{lem:ports}
Let $s$ be a sufficiently large multiple of $2\Delta$ and
$0\le t\le s/\log s$ an integer. There exists a connected simple
bipartite graph of order $s+2t$, maximum degree at most $\Delta$,
rank $ks/2+1$ and diameter $O(\log s)$ with $s$ original vertices
$V_*$ and $t$ designated degree-two vertices in a single part,
called ports. The other $t$ new vertices can be matched to the
ports by edges of the graph. For $A,B$ each equal to $V_*$ or to the port set, if nonempty,
\begin{equation}\label{eq:port}
 \frac{1}{|A||B|}\sum_{u\in A,\,v\in B}
             (d(u,v)-\log_q s)_+=O(1).
\end{equation}
\end{lemma}
\begin{proof}
The covering theorem of Hall, Puder and Sawin \cite{HPS}, applied to
$K_{\Delta,\Delta}$ with $s/(2\Delta)$ sheets, gives a simple
$\Delta$-regular bipartite Ramanujan graph of order $s$. The base
has only zero eigenvalues apart from $\pm\Delta$, and the new
eigenvalues have absolute value at most $2\sqrt q<\Delta$, so the
cover is connected.
We adapt the Chebyshev polynomial argument of Nestoridi and
Sarnak \cite{NS} for distances in Ramanujan graphs, retaining both
trivial eigenvectors in the bipartite case. Let $A$ be the adjacency
matrix of the graph. For the Chebyshev polynomial
$T_j$ of the first kind, $T_j(A/(2\sqrt q))$ has operator norm at most
one on the orthogonal complement of the constant and sign vectors.
For $u,v$ whose colours agree when $j$ is even and differ when $j$ is
odd, the contribution of those two vectors to the $uv$ entry is
\[
 \frac{2}{s}T_j\left(\frac{q+1}{2\sqrt q}\right)
 =\frac{q^{j/2}+q^{-j/2}}{s}.
\]
If $d(u,v)>j$ the whole entry vanishes, by the degree of the polynomial.
The squared norm of a row of the remaining matrix is at most one,
so for fixed $u$ there are at most $s^2q^{-j}$ such $v$ of the indicated
parity. For $j\ge1$, using degrees $j$ and $j-1$ bounds the
total number at distance greater than $j$ by $(1+q)s^2q^{-j}$.
Summing the tail from $\lceil\log_q s\rceil$ gives
\[
 \sum_v(d(u,v)-\log_q s)_+=O(s),\qquad \diam=O(\log s).
\]
For the diameter take $j>2\log_q s+2$.

Take a perfect matching by Hall's theorem. Choose $t$ matching edges
uniformly without replacement and replace each by a path of length
three. Designate the new vertex adjacent to the original endpoint in
the first part as a port and call that endpoint its anchor. Rank and
bipartiteness are preserved. Distances between original vertices grow
by at most a factor of three, giving the diameter bound.

For any two original vertices fix an old geodesic. Conditional on
the selection of any specified $b\le2$ matching edges, $b\le t$, the
expected increase in the length of this route is at most
\[
 2b+2\,\diam_{\rm old}\frac{t-b}{s/2-b}=O(1).
\]
For a pair sampled uniformly from the sets in \eqref{eq:port}, project
each sampled port to its anchor at cost one. Averaging first over the
selection, the anchors of two distinct sampled ports are a uniform
ordered pair of distinct first-part vertices. A single sampled anchor
is uniform in that part. Conditional on these anchors, the remaining
selection is uniform, so the preceding estimate applies. Together
with the row bound this proves \eqref{eq:port} in expectation for
each pair of sets, with coincident ports contributing zero excess.
Minimizing the sum of the nonnegative averages gives one selection
satisfying them all.
\end{proof}

For $R\ge R_*$ choose the largest multiple $s$ of $2\Delta$ satisfying
\[
 s\le \min\left\{\frac{R-2}{k},\sqrt{\frac nL}\right\}.
\]
Take $R_*$ sufficiently large that Lemma~\ref{lem:ports} applies.
Use one copy at each end. The combined rank is $r'=ks+2\le R$ and
$s\asymp m_R$. Thus $p$ and the number of vertices available to the
ends are known before the attached trees are grown. With
$t=\lfloor s/\log s\rfloor$ we have
\begin{equation}\label{eq:s}
 2\log_q(n/t)+\log_q s
 =2L-\log_q s+2\log_q\log s+O(1)=H_R+O(1).
\end{equation}

Choose one port of each copy for $x$ or $y$. Orient the bipartitions
so that the ports on the left belong to $X$ and those on the right
belong to $Y$. At each remaining port join the root of a new tree
by one edge. Give the root $q$ children. Expand shallowest leaves
two levels at a time as before. Every leaf has odd depth from its
tree root and hence the colour of its port. Every nonleaf of the
attached tree has full degree.

Distribute the expansions as evenly as possible among all $2(t-1)$
trees. The initial graphs fit since $s=o(n)$, and a remainder of
fewer than $q(q+1)$ vertices can be added at a leaf. Tree orders
differ by $O_\Delta(1)$ and are $\Theta(n/t)$. Each end has order
$n/2+O(D)$ and diameter $O(L)$. Take any spanning tree in each core
and keep all the attached trees. The exceptional weight in either
end is $O(s)=O(n/D)$.

Choose two independent vertices in one end with probabilities
proportional to their weights. The probability that at least one lies
in the core is $O(s/n)$, costing $O(sL/n)$ in expected distance.
Conditional on both vertices lying in attached trees, each tree has
probability $O(1/t)$ for either vertex and height at most
$\log_q(n/t)+O(1)$. The expected positive part of the interport
distance minus $\log_q s$ is $O(1)$ by Lemma~\ref{lem:ports}, since
each ordered pair of ports has probability $O(1/t^2)$.
The mean distance is therefore at most
$2\log_q(n/t)+\log_q s+O(1)=H_R+O(1)$, including the case of
coincident ports. Multiplying by half the square of the end weight
proves \eqref{eq:end}. This completes the construction for
\eqref{eq:achieve}.

\subsection{Minimum average distance at every rank}
We first record the feasible ranks for later use. On $u\ge4\Delta$
vertices these are the integers from zero through
\begin{equation}\label{eq:caps}
 R_{\rm all}(u)=\lfloor ku/2\rfloor+1,\qquad
 R_{\rm bip}(u)=\Delta\lfloor u/2\rfloor-u+1
\end{equation}
in the general and bipartite classes, respectively. The upper bounds
follow by summing degrees, on the smaller part in the bipartite case.
For the latter class use two parts indexed modulo $\lceil u/2\rceil$
and join $i$ in the first part to $i+j$ in the second for
$0\le j<\Delta$. Shifts zero and one give a Hamilton cycle. If $u$
is odd, delete a vertex. For the general class take the edges of
cyclic lengths $1,\ldots,\lfloor\Delta/2\rfloor$ on $u$ vertices.
When $\Delta$ is odd add a matching of size $\lfloor u/2\rfloor$
at cyclic length $\lfloor u/2\rfloor$. This length gives opposite
pairs for even $u$ and a Hamilton cycle for odd $u$. Both constructions
reach the indicated maximum, and retaining a spanning tree and any
required number of other edges gives every intermediate rank.

\begin{proof}[Proof of Theorem~\ref{thm:mean}]
Use any spanning tree. Put $H_*=n+2/k$ and sum \eqref{eq:short}
over the four choices of $i,j$. Since $\sum h=H_*$ and $\sum h_1=2r/k$,
\begin{equation}\label{eq:meanlow}
 2U\ge H_*^2\Phi(r)-\frac{4r}{k}H_*\ell(r)-O(n^2).
\end{equation}
The unsigned part of Lemma~\ref{lem:transfer} does not require
bipartiteness. Thus $\overline d(G)\ge\Xi_n(r)-O(1)$.
By \eqref{eq:compare} and monotonicity of $u\ell(u)$, the bound
also holds with $r$ replaced by any feasible upper bound $R\ge r$.

We construct graphs of exact rank $r$. For bounded $r$, use a
breadth-first tree with at most $q$ children and height $L+O(1)$,
reserving $4r$ vertices to attach a chain of $r$ disjoint squares by
bridges to a leaf. Use distinct incoming and outgoing vertices of each
square. This gives diameter at most $2L+O(1)$.

For $r$ above a sufficiently large fixed constant take the largest
multiple $s$ of $2\Delta$ with
\[
 s\le\min\{2(r-1)/k,n-4\Delta\}.
\]
We reserve $u$ vertices to correct the rank exactly. Take $u=n-s$ if
$n-s<6\Delta$, and $u=4\Delta$ otherwise. Then $s=2r/k+O(1)$,
$4\Delta\le u<6\Delta$ and $r_{\rm aux}=r-ks/2\ge1$ is a feasible rank
on $u$ vertices in the class under consideration. Indeed, when
$u=n-s$ this follows by subtracting $ks/2$ from \eqref{eq:caps}
at $n$, since $s$ is even. Otherwise $s+2\Delta\le n-4\Delta$,
so $r_{\rm aux}\le k\Delta$ by maximality of $s$.

Let $w=n-s-u$, and apply Lemma~\ref{lem:ports} with
$t=\lfloor\min(s/\log s,w/3)\rfloor$. If $w>0$ then $w\ge2\Delta$,
so $t\ge1$. In this case distribute $w-2t$ vertices as equally as possible among
$t$ rooted trees, each joined by an edge to one port. Fill each tree
in breadth-first order with at most $q$ children per vertex.
This graph has order $n-u$ and rank $ks/2+1$.
Take a disjoint graph of order $u$ and rank $r_{\rm aux}$ from \eqref{eq:caps}.
Delete one edge from the first graph and a nonbridge from the second,
then join the two pairs of exposed endpoints by two cross edges,
respecting colours in the bipartite case. The resulting simple graph
is connected, respects the degree bound, and has rank
$ks/2+1+r_{\rm aux}-1=r$. The deleted edge of the first graph can be traversed
via the second at a cost of $O(1)$ extra steps. Pairs involving one
of the $u$ reserved vertices contribute $O(L/n)$ to the mean.

Project each of the $w$ new vertices onto its associated port,
including both subdivision vertices of each selected edge. For
$w>0$ the projection distance is at most $\log_q(n/t)+O(1)$.
Conditional on sampling a new vertex uniformly, each port has
probability $O(1/t)$. By the three averages in \eqref{eq:port},
the mean distance is at most
\[
 \log_q s+2(w/n)\log_q(n/t)+O(1),
\]
where the second term is zero for $w=0$. Here sampling with replacement
affects the bound by $O(L/n)$. If $w/3<s/\log s$, then $s\asymp n$
and $w=O(n/\log n)$, so this bound and $\Xi_n(r)$ both equal $L+O(1)$.
Otherwise $\log_q(n/t)=\log_q(n/s)+\ell(r)+O(1)$. Substituting
$w=n-s-O(1)$ and using $(s/n)\log_q(n/s)=O(1)$ gives exactly
$\Xi_n(r)+O(1)$. This proves both versions of the theorem.
\end{proof}

\section{Extremal ratios and ranks}\label{sec:finish}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
The upper bound in \eqref{eq:main} follows from \eqref{eq:sharp} and the discussion after it.
The construction with $p=0$ gives the reverse bound by
\eqref{eq:achieve}. For $0\le r\le A\sqrt n$, use $R=r$ and
$p=r-r'$ in the construction. For large $n$ the condition
$r\le b_0\sqrt{nL}$ holds, and $1+p^2/n\le1+A^2$. The upper bound
follows from $M_{=r}(n)\le M(n,r)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
Feasibility follows from \eqref{eq:caps}. We first prove
\eqref{eq:gap}. Theorem~\ref{thm:main} gives
$\alpha-M(n,r)\le K_0\eta$ uniformly, for a fixed $K_0>0$.
Choose $K>2K_0$ in \eqref{eq:near}. If a graph of rank $r$ lies
outside that range, then
\[
 M(n,r)-\rho(G)\ge\tfrac12(\alpha-\rho(G))
 \gtrsim r/n\ge g_n(r)
\]
by Lemma~\ref{lem:global}. Otherwise, apply \eqref{eq:sharp} with
$R=r$, use \eqref{eq:quadratic}, $abD\asymp n^2P$, and minimize
$H_r/D+cD/n$. Subtracting \eqref{eq:main} in deficit form gives
\[
 M(n,r)-\rho(G)\ge c_3\frac{r^2}{nP}-O(1/P)
 \ge c_3 g_n(r)-O(1/P)
\]
for a fixed $c_3>0$. Taking the maximum over $\rho(G)$ at exact rank
proves the lower bound.

For the upper bound, when $r\le b_0P$ use \eqref{eq:achieve} with
$p=r-r'\le r$. In this interval $r^2/(nP)\le(1+b_0)g_n(r)$.
For $b_0P<r\le b_1n$, where $b_1>0$ is a sufficiently small
constant, choose $D=10r+1$ and a bare path of length $D$. Add the
$r$ disjoint squares starting at indices $1+4j$
for $0\le j<r$. Attach $k$ leaves at each such index and join
one to the path vertex two steps ahead. Use the two tree ends of Section~\ref{sec:construct}, dividing the remaining
order equally up to a bounded remainder. Taking, for example,
$b_1=1/[4(10+k)]$ leaves both ends of order $\Theta(n)$. Their
diameters are $O(L)$ and only $O(1)$ weight in each is of the
exceptional colour. The level assignment used above gives
$W\gtrsim n^2D$. Within the ends the contribution to $S$ is $O(n^2L)$,
between them it is $O(nD)$, and pairs meeting the internal groups
contribute $O(nD^2)$. Thus
\[
 \alpha-\rho(G)\lesssim L/D+D/n\lesssim r/n\lesssim g_n(r).
\]
Here $r>b_0P$ was used in both final comparisons.
Lemma~\ref{lem:global} gives $M(n,r)\le\alpha$ for large $n$.
Finally, for $r>b_1n$ the gap is at most one and $g_n(r)$ is bounded
away from zero. This proves \eqref{eq:gap}.

We next determine the coefficient in \eqref{eq:expansion}.
For $r\le b_0P$ the upper bound on the gap follows from
\eqref{eq:achieve} with $p\le r$. Let $G$ maximize $\rho$ at exact
rank $r$. By that construction, after increasing the fixed $K$ if
needed, \eqref{eq:near} holds. Put $Q_n=\sqrt n+r$. Comparing
\eqref{eq:sharp} with \eqref{eq:achieve} and using
\begin{equation}\label{eq:balance}
 \frac{H_r}{D}+\frac{cD}{n}-2\sqrt{\frac{cH_r}{n}}
       =\frac{c(D-D_r)^2}{nD}
\end{equation}
gives
\[
 X_*+(a-b)^2F=O(nQ_n^2),\qquad
 D=D_r+O(Q_n),\qquad a,b=n/2+O(nQ_n/P).
\]
In particular \eqref{eq:exception} gives $N\ge r-O(Q_n^2/P)$.
Since $N\le r$ and $a+b=n+2/k$, \eqref{eq:packing} yields
\[
 E_{\rm win}\ge
 \frac{\Delta n}{4k^2}r^2
 -O\left(nr+\frac{nrQ_n^2}{P}\right).
\]
Use this in \eqref{eq:full}. In the main term
$1/(abD)=4/(n^2D_r)+O(Q_n/(n^2P^2))$ since $a,b\asymp n$
and $D,D_r\asymp P$. As $\delta=k/\Delta$ and
$rQ_n^2=O(nP+r^3)$, the resulting inequality is
\[
 \alpha-\rho(G)\ge
 2\delta^2\sqrt{\frac{cH_r}{n}}+\frac{r^2}{\Delta nD_r}
 -O\left(\frac1P+\frac{r^3}{nP^2}\right).
\]
This proves \eqref{eq:expansion} by \eqref{eq:main} when $r\le b_0P$.
On $b_0P<r\le P$, both the gap and the displayed leading correction
are $O(r^3/(nP^2))$ by \eqref{eq:gap}, so the estimate extends to
that interval.
\end{proof}

\subsection{Structure at the accuracy of the expansion}
\begin{proof}[Proof of the near-optimal assertions of Theorem~\ref{thm:rank}]
The hypothesis and \eqref{eq:main} imply \eqref{eq:near} for a
sufficiently large fixed $K$. By \eqref{eq:sharp} and the identity
\[
 \frac{H_R}{D}+\frac{cD}{n}-2\sqrt{\frac{cH_R}{n}}
   =\frac{c}{nD}\left(D-\sqrt{\frac{nH_R}{c}}\right)^2,
\]
we get $D=\sqrt{nH_R/c}+O(\sqrt n)$ and
\begin{equation}\label{eq:slack}
 (a-b)^2 F+E+J=O(n^2).
\end{equation}
Since $F\asymp L$ and $a-b=\Delta(|X|-|Y|)/k$, this gives the
balance of the two parts. Equation~\eqref{eq:quadratic} yields
$r=O(\sqrt n)$. The version of \eqref{eq:sharp} with $\Psi$ gives
$(\Psi-H_R)/D\le O(1/\sqrt{nL})$, hence $\Psi\le H_R+O(1)$.
The observation following \eqref{eq:scale} now gives the asserted
order of $r_0$.

For the ordinary vertex count put $f(v)=\min(d(x,v),d(y,v))$.
By the unsigned identity in Lemma~\ref{lem:transfer} and
\eqref{eq:centres},
$\sum_v f(v)=\sum_v h(v)f(v)+O(n)=O(nL)$.
Each vertex outside the two balls contributes at least $\beta D$.
There are therefore $O(nL/D)=O(\sqrt{nL})$ such vertices.

To bound the rank in each smaller ball, take $C_0$ sufficiently large
in terms of the constants in \eqref{eq:centres}. We may and do choose
the tree in Section~\ref{sec:path} to span the induced balls of radius
$C_0L$ internally as well. Extend the geodesic segments in the smaller
balls first and then in the larger ones. This does not affect the
bounds for the centres. The ball of radius $C_0L/4$ at $x$ contains
$\Omega(n)$ weight $w$ of colour $X$ by \eqref{eq:centres} and
$\sum z=O(D)$. Let $s_x$ be the rank in the ball of radius $C_0L$.
Geodesics between those retained vertices stay in this larger of the
two concentric balls. By Lemma~\ref{lem:short}, the sum of their
weighted shortfalls at $\Phi(s_x)$ is $O(n^2)$. The corresponding
weighted excess at $F$ is at most $J=O(n^2)$. Since
\[
 \Phi(s_x)-F\le(\Phi(s_x)-d)_++(d-F)_+
\]
for each distance $d$, and the retained pair weight is $\Omega(n^2)$,
it follows that $\Phi(s_x)\le F+O(1)$. By \eqref{eq:compare},
$1+s_x\gtrsim1+r_0$. The same holds at $y$, and both ranks are
at most $r_0$. This proves the near-optimal assertions.
\end{proof}

\subsection{The rank of an exact maximizer}\label{sec:replace}
It remains to improve $r=O(\sqrt n)$ for graphs attaining $M(n,R)$.
We compare two graphs with identical ends. This removes an $O(n^2)$
error that would otherwise obscure the cost of cycles in the middle.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:rank}]
Suppose $G$ attains $M(n,R)$. Put $M_0=n/D\asymp\sqrt{n/L}$. We first
find two bridges of the geodesic, one with index in $[\beta D,2\beta D]$
and one in $[(1-2\beta)D,(1-\beta)D]$. Let $A$ consist of the path
and the off-path neighbours in $T$ of its internal vertices.
Take $f$ equal to zero when the distance to the nearer of $x,y$ is at
most $\beta D/4$, equal to one at distances at least $\beta D/2$, and
linear in between. Its Lipschitz constant is $O(1/D)$. The unsigned
identity in Lemma~\ref{lem:transfer} gives
\[
 \sum_v f(v)=\sum_v h(v)f(v)+O(n/D).
\]
Where $f>0$, every unit of $w$ contributes $\Omega(nD)$ to $J$
against weight within $\beta D/8$ of its centre. Thus $\sum wf=O(M_0)$ by
\eqref{eq:slack}. Each $z_i$ has mass $1+\ell_i$, equal to the
number of vertices of $A$ grouped at $i$, and lies within $O(L)$
of $v_i$. Hence $\sum zf=\sum_{v\in A}f(v)+O(L)$. Only $O(M_0)$
vertices outside $A$ are at distance at least $\beta D/2$ from both
centres.

In the layers $\{u:d(x,u)=i\}$ for $\beta D\le i\le(1-\beta)D$,
an off-path vertex in $A$ of graph degree at least two has either an
incident edge outside $T$ or a child outside $A$ at distance at least
$\beta D/2$ from both centres. Distinct parents have distinct children.
Thus in all but $O(r+M_0)=o(D)$ of these layers the only nonleaf
of $G$ is $v_i$. Two consecutive such layers force $v_iv_{i+1}$ to
be a bridge. Any alternative simple $x,y$ path avoiding that edge
would have to cross between the layers at two nonleaves. This proves
the claim about bridges.

Deleting the bridges isolates a middle component $M$, whose path
indices form an interval $I$ containing both windows. Let $m=|V(M)|$,
$s=|I|$ and $U_m=\sum_{v\in M}w(v)$. Each vertex of $M$ is far from
both centres since reaching either one requires crossing the corresponding bridge. The restriction of $T$ to $M$ has two boundary
edges, so the total $h$ weight there is exactly $m$. All the branches
at indices in $I$ lie in $M$. It follows that
\begin{equation}\label{eq:order}
 U_m=O(M_0),\qquad m-s=\sum_{i\in I}\ell_i+U_m,\qquad m=O(D).
\end{equation}

Keep the original $a,b$ fixed throughout this comparison.
Write $C_i=A_i,C'_i=B_i$ at an $X$ position and interchange them
at a $Y$ position. Put
\[
 g_i=\frac{q\min(C_i,C'_i)-C_i}{k}.
\]
By \eqref{eq:local} the selected cost is at least $C_i+\ell_i g_i$,
and $m_i=C_i+k\min(g_i,0)$. In $I$ both $A_i$ and $B_i$ are
$\Omega(nD)$. The only places where $|g_i|$ can be small compared
with $nD$ are $Y$ positions in the left window and $X$ positions in
the right window. In the respective coordinates there
\[
 g_i=(b+qa)(i-T_1)/k,\qquad
 g_i=(a+qb)(i-T_2)/k,
\]
respectively. In particular $O(t+1)$ positions have $|g_i|\le nt$
when $t=o(D)$. Outside this set each unit of discrepancy between
$\ell_i$ and $k\mathbf1_{\{g_i<0\}}$ costs at least $nt$ in $E_i$.
Taking $t=\sqrt n$ and using \eqref{eq:slack} and \eqref{eq:order},
\[
 m-s=k|\{i\in I:g_i<0\}|+O(\sqrt n).
\]

Consider $k$ possible leaves at each $i$, each with price $g_i$.
Choose the $m-s$ cheapest places, breaking ties arbitrarily. Both
windows contain intervals of length $\Omega(D)$ on either side of
their thresholds. The displayed linear formulas, with slopes
$\Theta(n)$ on every other index, imply that there are enough places
and that the last price $\theta$ satisfies $|\theta|=O(n\sqrt n)=o(nD)$.
In particular $\theta<\min_{i\in I}C_i$ for large $n$. This uses
the fact that the cuts are a positive fraction of $D$ from both ends.
Every chosen place has $C'_i<C_i$, since otherwise $g_i=C_i$.
Consequently actual leaves realize these prices exactly. Their total
cost together with the path positions is
\begin{equation}\label{eq:best}
 P_*=\sum_{i\in I}C_i+\theta(m-s)+
             k\sum_{i\in I}\min(g_i-\theta,0).
\end{equation}
Replace $M$ by this path with leaves, keeping the two bridges and
the exterior unchanged. The new graph $G'$ is bipartite, has the
same order and degree bound, and has no larger rank. Use the same
exterior trees. All exterior colours, weights and pair distances
are unchanged, since the length between the two bridge attachments
is unchanged.

We detail the cancellation in the comparison. For either graph, the
sum of $(\alpha-\mathbf1_{\{\sigma(u)\ne\sigma(v)\}})d(u,v)$ over
pairs meeting the middle differs from the corresponding contribution
to $\delta^2 S$ by $O(nD+D^3)$. For pairs internal to the middle
both sums are $O(D^3)$, since both diameters are $O(D)$.
For mixed pairs apply the two identities of Lemma~\ref{lem:transfer}
in each variable on its own component. Restricting either identity
to a tree component of order $u$ introduces at most two boundary
terms. Each cut edge with inside endpoint $v$ adds $-f(v)$ in
the unsigned identity and $-\sigma(v)f(v)$ in the signed one, since
the degrees still include that edge. Both terms are $O(D)$.
Thus a distance function incurs error $O(u+D)$ in that variable.
The middle contributes $O(D)$ per exterior vertex, and the exterior
$O(n)$ per middle vertex, with bounded weights. The signed and
unsigned combination is exactly the one in \eqref{eq:transfer}.
This proves the stated comparison.

We have $|W(G)-W(G')|=O(nD^2)$, since only pairs meeting $M$ can
change. By optimality $\rho(G)\ge\rho(G')$, and
$\alpha-\rho(G)=O(D/n)$. Subtracting the two comparisons gives
\[
 \delta^2(S(G)-S(G'))\le
 (\alpha-\rho(G))(W(G)-W(G'))+O(D^3)=O(D^3).
\]
For mixed pairs the same-colour cost of each selected unit in $G$
is its site cost up to $O(D^2+nL)=O(D^2)$, by the triangle
inequality and \eqref{eq:centres}. In fact the exterior colour masses
differ from $a,b$ by $O(D)$ and their moments are $O(nL)$.
The same exterior data give the same error per unit for $G'$.
Every residual unit in $M$ costs at least $c_*nD$ against exterior
weight near its own centre, for some $c_*>0$. Cancelling the exterior
terms and using \eqref{eq:order} and \eqref{eq:best} yields
\begin{equation}\label{eq:comparecost}
 \sum_{i\in I}\bigl[\ell_i(g_i-\theta)+k(\theta-g_i)_+\bigr]
       +(c_*nD-\theta)U_m\lesssim D^3.
\end{equation}
All terms are nonnegative for large $n$.

In the left window at a $Y$ position the bracket equals the right
side of \eqref{eq:slot} with $T_1$ replaced by
$T_1+k\theta/(b+qa)$. The analogous shift on the right is
$k\theta/(a+qb)$. Applying \eqref{eq:sort} with these shifted
thresholds gives $n(N^2-O(N))\lesssim D^3$. Thus
\[
 N=O(1+\sqrt{D^3/n})=o(M_0).
\]
All nonstandard edges together number $O(M_0)$ by
\eqref{eq:exception} and \eqref{eq:slack}. This proves $r=O(M_0)$.
Combining it with $r\le R$ and the two local lower bounds completes
the proof.
\end{proof}

\clearpage
\section{Concluding remarks}
Two features of the answer are sensitive to the formulation of the
problem. First, Theorem~\ref{thm:rank} determines the order of the
rank of every maximizer under a bound. An exact maximizer can be
compared with a graph of smaller rank, a freedom used in
Section~\ref{sec:replace}. Prescribing the rank removes this freedom.
For $r$ comparable to $P$, the error in \eqref{eq:expansion} is
comparable to its main term. Does the limit
\[
 \lim_{n\to\infty}\frac{n}{P}
 \left(M(n,\lfloor tP\rfloor)-M_{=\lfloor tP\rfloor}(n)\right)
\]
exist for every fixed $t>0$? Even for $R=\infty$ the limiting
constant, if any, in the normalized rank $r(G)/\sqrt{n/L}$ of an exact
maximizer $G$ remains undetermined by our bounds.

Second, the degree constraint is essential. For unrestricted degrees,
join one leaf in the example of Section~1 to the path vertex two
steps from its support. This makes the graph unicyclic and preserves
bipartiteness. All pairs of unmodified leaves at opposite ends retain
their distances. The ratio still tends to one, giving the supremum
in the first part of \cite[Problem 4.3]{Chen} even within unicyclic
graphs. The fixed-order comparison between unicyclic and multicyclic
graphs without a degree bound is a separate question.

\paragraph{Use of artificial intelligence.}
The author used ChatGPT (OpenAI) to explore proof strategies,
develop mathematical arguments, and draft and polish the English text.
The author takes full responsibility for the content of this paper,
including the correctness of the proofs.

\paragraph{Data availability.}
All arguments are theoretical and require no empirical data sets.


\small
\begin{thebibliography}{99}
\raggedright\setlength{\itemsep}{2pt}
\bibitem{Chen}
X. Chen, S. Karimi, K. Xu, M. Lewinter, E. Choi, A. Delgado and
T. Do\v{s}li\'c,
Extremal trees with respect to bi-Wiener index,
\emph{Bull. Malays. Math. Sci. Soc.} \textbf{47} (2024), article 156.
\href{https://doi.org/10.1007/s40840-024-01757-6}{doi:10.1007/s40840-024-01757-6}.

\bibitem{Fisch}
M. Fischermann, A. Hoffmann, D. Rautenbach, L. Sz\'ekely and L. Volkmann,
Wiener index versus maximum degree in trees,
\emph{Discrete Appl. Math.} \textbf{122} (2002), 127--137.
\href{https://doi.org/10.1016/S0166-218X(01)00357-2}{doi:10.1016/S0166-218X(01)00357-2}.

\bibitem{HPS}
C. Hall, D. Puder and W. F. Sawin,
Ramanujan coverings of graphs,
\emph{Adv. Math.} \textbf{323} (2018), 367--410.
\href{https://doi.org/10.1016/j.aim.2017.10.042}{doi:10.1016/j.aim.2017.10.042}.

\bibitem{Ivanciuc}
O. Ivanciuc, T. Ivanciuc, D. J. Klein, W. A. Seitz and A. T. Balaban,
Wiener index extension by counting even/odd graph distances,
\emph{J. Chem. Inf. Comput. Sci.} \textbf{41} (2001), 536--549.
\href{https://doi.org/10.1021/ci000086f}{doi:10.1021/ci000086f}.

\bibitem{JT}
F. Jelen and E. Triesch, Superdominance order and distance of trees
with bounded maximum degree,
\emph{Discrete Appl. Math.} \textbf{125} (2003), 225--233.
\href{https://doi.org/10.1016/S0166-218X(02)00195-6}{doi:10.1016/S0166-218X(02)00195-6}.

\bibitem{Jurkiewicz}
M. Jurkiewicz, Tensor networks with restricted average distance,
\emph{Symmetry} \textbf{18} (2026), article 2101.
\href{https://doi.org/10.3390/sym18122101}{doi:10.3390/sym18122101}.

\bibitem{LMX}
C. Le Merdy and Q. Xu,
Maximal theorems and square functions for analytic operators on
$L^p$-spaces,
\emph{J. Lond. Math. Soc.} (2) \textbf{86} (2012), 343--365.
\href{https://doi.org/10.1112/jlms/jds009}{doi:10.1112/jlms/jds009}.

\bibitem{Li}
Y. Li, Extremal bi-Wiener indices of unbranched catacondensed
benzenoids and polyphenyl hexagonal chains,
\emph{AIMS Math.} \textbf{11} (2026), 21973--21988.
\href{https://doi.org/10.3934/math.2026888}{doi:10.3934/math.2026888}.

\bibitem{NS}
E. Nestoridi and P. Sarnak,
Bounded cutoff window for the non-backtracking random walk on Ramanujan graphs,
\emph{Combinatorica} \textbf{43} (2023), 367--384.
\href{https://doi.org/10.1007/s00493-023-00017-8}{doi:10.1007/s00493-023-00017-8}.

\bibitem{SWW}
N. S. Schmuck, S. G. Wagner and H. Wang,
Greedy trees, caterpillars, and Wiener-type graph invariants,
\emph{MATCH Commun. Math. Comput. Chem.} \textbf{68} (2012), 273--292.

\bibitem{Wiener}
H. Wiener, Structural determination of paraffin boiling points,
\emph{J. Am. Chem. Soc.} \textbf{69} (1947), 17--20.
\href{https://doi.org/10.1021/ja01193a005}{doi:10.1021/ja01193a005}.
\end{thebibliography}
\end{document}